\documentclass[11pt]{article}
\usepackage[a4paper,margin=2.6cm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\cl}[1]{\lceil #1\rceil}

\newcommand{\strip}[6]{%
  \begin{scope}
    \foreach \i in {0,...,#1} { \draw[gray!45, dashed] (\i,0) -- (\i,1); }
    \foreach \i in {1,...,#1} { \draw[gray!45, dashed] (\i-1,0) -- (\i,0); \draw[gray!45, dashed] (\i-1,1) -- (\i,1); }
    \foreach \b in {#5} { \fill[blue!12] (\b+0.06,0.06) rectangle (\b+0.94,0.94); }
    \foreach \v in {#2} { \draw[very thick] (\v,0) -- (\v,1); }
    \foreach \b in {#3} { \draw[very thick] (\b,1) -- (\b+1,1); }
    \foreach \b in {#4} { \draw[very thick] (\b,1) -- (\b+1,1); \draw[very thick] (\b,0) -- (\b+1,0); }
    \node[anchor=west, font=\small] at (#1+0.3,0.5) {#6};
  \end{scope}}

\title{Narrow misère Dots-and-Boxes: the first player\\ completes at most $\fl{(n-1)/4}$ boxes}
\author{Vamshi Jandhyala}
\date{18 December 2026 (v1: 30 November 2026)\\[2pt]\small Preprint v2, doi:10.5281/zenodo.25379416; \texttt{github.com/jvvk/mathematics}, tag
\texttt{narrow-misere-dots-and-boxes-v2}}

\begin{document}
\maketitle

\begin{abstract}
In misère Dots-and-Boxes the player who completes fewer boxes wins. Collette, Demaine, Demaine and Langerman showed
that the first player wins on a $1\times n$ board with a strategy that completes at most $\fl{(n-1)/3}$ boxes, and
asked whether the second player can force the first to complete that many. The answer is no for $n=4,7,8$ and every
$n\ge10$: the same strategy, with its free choices made by a simple rule, completes at most $\fl{(n-1)/4}$ boxes
against every opponent. The proof is a potential function that counts the second player's remaining threats. Exact
search shows that $\fl{(n-1)/4}$ is the optimal score for $n\le 12$, and we conjecture that it is optimal for every $n$.
\end{abstract}

\section{A question to try first}

Seven boxes stand in a row, a $1\times7$ board of dots. Two players take turns drawing one unit edge; a player who
completes a box must draw another edge, and the player who completes \emph{fewer} boxes wins. The first player can win,
and the known bound for her strategy \cite{CDDL} allows her to complete $\fl{(7-1)/3}=2$ boxes. Can she make sure of
completing at most one? Stop and try it before reading on.

She can. Her first move is the edge between the second and third boxes, and the rest of this note explains how to
continue and why she then never completes more than $\fl{(n-1)/4}$ boxes on a board of $n$ boxes.

\section{The game and the result}

The board has boxes $0,1,\dots,n-1$ in a row. There are $n+1$ vertical edges $v_0,\dots,v_n$, where $v_b$ and $v_{b+1}$
are the sides of box $b$, and each box has a top and a bottom edge. The edges $v_1,\dots,v_{n-1}$ are \emph{interior};
the other $2n+2$ edges are \emph{boundary} edges, each a side of exactly one box. Boxes $0$ and $n-1$ are \emph{end
boxes}. Players alternate turns; a turn is a sequence of edges in which every edge but the last completes a box (a turn
ends with the first edge that completes nothing, or when the board is full). Each box counts for the player who
completes it. Write $h_b\in\{0,1,2\}$ for the number of drawn horizontal edges of box $b$.

Collette, Demaine, Demaine and Langerman \cite{CDDL} proved that the first player (P1) wins misère $1\times n$
Dots-and-Boxes for every $n$, with a strategy that completes at most $\fl{(n-1)/3}$ boxes, and they asked: can Player~2
(P2) force P1 to complete $\fl{(n-1)/3}$ boxes? They conjectured that their strategy is optimal up to an additive
constant.

\begin{theorem}\label{thm:main}
For every $n\ge1$, P1 has a strategy for $1\times n$ Dots-and-Boxes that completes at most $\fl{(n-1)/4}$ boxes,
whatever P2 does.
\end{theorem}

\begin{corollary}
P2 cannot force P1 to complete $\fl{(n-1)/3}$ boxes when $n=4,7,8$ or $n\ge10$, so the answer to the question of
\cite{CDDL} is no. In misère play P1 wins by at least $n-2\fl{(n-1)/4}$ boxes.
\end{corollary}

The corollary needs only $\fl{(n-1)/4}<\fl{(n-1)/3}$, which holds exactly for those $n$. The strategy is the one of
\cite{CDDL}; what is new is how its free choices are made, and an accounting that charges every box P1 completes to
four interior edges where \cite{CDDL} charged three.

\section{The strategy}

\begin{definition}
A box $b$ with $1\le b\le n-2$ is \emph{attackable} if $h_b=0$ and both its sides are undrawn, and \emph{pending} if
$h_b=1$ and exactly one of its sides is drawn. A \emph{segment} is a maximal run of consecutive boxes with no drawn
interior edge between them.
\end{definition}

An attackable box is one P2 can start to turn against P1; a pending box is a trap already half built. P1's strategy
has two phases.

\medskip\noindent\textbf{Move 1.} If $n\ge4$, draw $v_2$; if $n=2,3$, draw $v_1$. (For $n=1$ there is no interior
edge and play starts in Phase II.)

\medskip\noindent\textbf{Phase I} (some interior edge is undrawn). Let $e$ be the last edge of P2's turn.
\begin{itemize}
\item[(R1)] If $e$ is a horizontal edge of a box $b$ that was attackable before $e$, let $b$ be the $i$-th box from
the left of its run of consecutive attackable boxes. Draw $v_{b+1}$ if $i$ is odd and $v_b$ if $i$ is even.
\item[(R2)] Otherwise, if $e$ is a boundary edge of a box with exactly one undrawn interior side, draw that side.
\item[(F)] Otherwise, and also after any turn-continuing completion of her own, make a \emph{free move}: (F1) if a box
is pending, draw its undrawn side; else (F2) if a run of attackable boxes $r_1,r_2,\dots$ has length at least two, draw
the edge between $r_1$ and $r_2$; else (F3) if some box is attackable, draw one of its sides; else (F4) draw any
undrawn interior edge.
\end{itemize}
\noindent\textbf{Phase II} (every interior edge is drawn). Draw any edge that completes no box.

\medskip
Every rule draws an interior edge in Phase I, and (R1), (R2) draw an interior side of the box P2 just played in, as
the strategy of \cite{CDDL} requires; (F) fills in its ``arbitrary'' choices. Figure~\ref{fig:play} shows a typical
exchange.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.62]
\begin{scope}[yshift=6cm]\strip{9}{2}{}{}{3,4,5,6,7}{after move 1: one run of 5, $Q=3$, $\Phi=2$}\end{scope}
\begin{scope}[yshift=4cm]\strip{9}{2,4}{3}{}{5,6,7}{P2 attacks box 3 ($i=1$), P1 draws $v_4$: $Q=1+2$}\end{scope}
\begin{scope}[yshift=2cm]\strip{9}{2,3,4}{}{3}{5,6,7}{P2 cashes box 3, P1 completes it\dots}\end{scope}
\begin{scope}[yshift=0cm]\strip{9}{2,3,4,6}{}{3}{7}{\dots and her free move splits the run: $Q=1$, $\Phi=1$}\end{scope}
\end{tikzpicture}
\caption{The potential at work on a $1\times9$ board. Shaded boxes are attackable, thick edges are drawn (only one
horizontal of each box is shown thick when $h_b=1$). P2's attack makes box $3$ pending; cashing it costs P1 one box,
and her free move then removes two attackable boxes, so $\Phi$ falls by one for the box she completed.}
\label{fig:play}
\end{figure}

\section{Proof of Theorem~\ref{thm:main}}

We look at positions in Phase I with P2 to move, after P1's reply.

\begin{lemma}\label{lem:inv}
In Phase I, after each reply of P1:
\begin{enumerate}
\item every box with $h_b\ge1$ has a drawn interior side, and every box with $h_b=2$ has all its interior sides
drawn;
\item the attackable boxes of a segment are exactly its boxes other than its first and last box and the end boxes,
so they form one run;
\item no edge has completed two boxes at once, and P1 has completed a box only when answering, by (R2), the second
horizontal edge of a pending box.
\end{enumerate}
\end{lemma}

\begin{proof}
A horizontal edge that completes nothing can only be the last edge of a P2 turn, and P1 answers it at once. If it is
the first horizontal of a box with an undrawn interior side, (R1) or (R2) draws such a side. If it is the second
horizontal of a box whose interior sides are not all drawn, then by induction exactly one side was drawn, the box was
pending, and (R2) draws the other side. This gives 1. A box between two undrawn interior edges therefore has $h_b=0$,
which is 2. By 1, at the moment an interior edge is drawn, every adjacent box with $h=2$ already has that edge drawn,
except a pending box that has just received its second horizontal; so an interior edge completes at most that box,
and a free move or an (R1) reply completes nothing. A boundary edge is a side of one box only. This gives 3.
\end{proof}

Write $P$ for the number of pending boxes and $a_s$ for the number of attackable boxes in segment $s$, and set
\[
Q=P+\sum_s \cl{a_s/2},\qquad \Phi=\cl{Q/2}.
\]
After move 1 there are no pending boxes. For $n\ge4$ the attackable boxes are $3,4,\dots,n-2$, so
\[
\Phi=\cl{\tfrac12\cl{\tfrac{n-4}2}}=\cl{\tfrac{n-4}4}=\fl{\tfrac{n-1}4};
\]
for $n=2,3$ no box is attackable and $\Phi=0=\fl{(n-1)/4}$.

\begin{lemma}[cutting a run]\label{lem:cut}
Drawing the edge between $r_i$ and $r_{i+1}$ in a run $r_1,\dots,r_a$ leaves runs of lengths $i-1$ and $a-i-1$, and
$\cl{(i-1)/2}+\cl{(a-i-1)/2}\le\cl{a/2}$, with $\cl{(i-1)/2}+\cl{(a-i-1)/2}=\cl{a/2}-1$ when $i$ is odd. Drawing the outer
side of a box at the end of a run (the side not shared with another box of the run) shortens the run by one. So drawing an interior edge never increases $\sum_s\cl{a_s/2}$.
\end{lemma}

\begin{proof}
The first claim is $\cl{x/2}+\cl{y/2}\le\cl{(x+y)/2}+1$ with $x+y=a-2$; for odd $i$, $i-1$ is even and the sum is
$\cl{(a-2)/2}$.
\end{proof}

\begin{lemma}\label{lem:pot}
Over one P2 turn and P1's reply, $\Phi$ never increases, and it decreases by at least one when P1 completes a box.
\end{lemma}

\begin{proof}
Completing edges of P2 touch only boxes whose sides are all drawn, so they change neither $P$ nor any $a_s$. Let $e$ be
the last edge of P2's turn.

\emph{An attack:} $e$ is a horizontal edge of an attackable box $b=r_i$. After P1's reply $b$ is pending, and the
reply can also turn a neighbouring pending box into a box with both sides drawn, so $P$ rises by at most one.
If $i$ is odd and $i<a$, P1 draws $v_{b+1}$, which removes $b,r_{i+1}$ and leaves runs of $i-1$ and $a-i-1$; if $i$
is even she draws $v_b$, which removes $r_{i-1},b$ and leaves runs of $i-2$ and $a-i$. In both cases the sum of the
halves is $\cl{(a-2)/2}=\cl{a/2}-1$ (as in Lemma~\ref{lem:cut}, with $i-2$ even in the second case). If $i=a$ is odd,
P1 draws $v_{b+1}$, the outer side of the last box, which removes $b$ only and leaves one run of the even length
$a-1$, with $\cl{(a-1)/2}=\cl{a/2}-1$ (this includes $a=1$). So $Q$ does not increase.

\emph{A cash:} $e$ is the second horizontal of a pending box $b$. P1 draws its last side and completes $b$; $P$ falls
by one, and the drawn edge cannot increase the rest (Lemma~\ref{lem:cut}, or it makes a neighbouring pending box
non-pending). She then makes a free move. (F1) lowers $P$ by one; otherwise (F2) lowers $\sum\cl{a_s/2}$ by one by
Lemma~\ref{lem:cut} with $i=1$; otherwise (F3) removes a lone attackable box, lowering the sum by one. So $Q$ falls by
at least two and $\Phi$ by at least one. If none of (F1)--(F3) applies, then $P=0$ and no box is attackable, so $Q=0$
while $Q\ge1$ before the cash, and again $\Phi$ falls by one. If no interior edge is left, Phase I has ended and
$\Phi=0$.

\emph{Anything else.} After P1's reply no new box is pending. The only way $e$ can make a box pending is as the
first horizontal of a box $b$ with $1\le b\le n-2$ and exactly one side drawn (for example box $1$ after move $v_2$);
then (R2) draws its other side at once. A box with $h_b=1$ already has a drawn side (Lemma~\ref{lem:inv}), so no other
edge can make a box pending. Every interior edge drawn by $e$, by (R2) or by a free
move only shortens runs (Lemma~\ref{lem:cut}) or turns a pending box into a box with both sides drawn. So $Q$ does not
increase.
\end{proof}

By Lemma~\ref{lem:inv}, P1 completes boxes in Phase I only on cashes, one box per cash, and each cash lowers $\Phi$ by
at least one (Lemma~\ref{lem:pot}). Since $\Phi\ge0$ and $\Phi$ never increases, P1 completes at most
$\fl{(n-1)/4}$ boxes in Phase I.

In Phase II she completes none. Suppose P1 is to move and every undrawn edge would complete a box. Every box is then
complete or has exactly one undrawn edge, so if $c$ boxes are complete, $3n+1-(n-c)=2n+1+c$ edges are drawn. No edge
has completed two boxes (Lemma~\ref{lem:inv} in Phase I; boundary edges in Phase II), so exactly $c$ of these edges
continued a turn, and $2n+1$ turns have ended. The next turn is then P2's, a contradiction. This is the counting of
\cite{CDDL}. Hence P1 completes at most $\fl{(n-1)/4}$ boxes in all. \qed

\section{How good is $\fl{(n-1)/4}$?}

An exact search over all positions ($h_b\in\{0,1,2\}$ and the set of drawn vertical edges determine a position)
gives the least number of boxes P1 can guarantee when P2 plays only to make her complete boxes:

\begin{center}
\begin{tabular}{c|cccccccccccc}
$n$ & 1&2&3&4&5&6&7&8&9&10&11&12\\\hline
optimal & 0&0&0&0&1&1&1&1&2&2&2&2\\
$\fl{(n-1)/3}$ & 0&0&0&1&1&1&2&2&2&3&3&3
\end{tabular}
\end{center}

\noindent So Theorem~\ref{thm:main} is exact for $n\le12$. For $n\le10$ the search also solves the misère game itself
(each player minimising own boxes minus the other's): P1 wins by exactly $n-2\fl{(n-1)/4}$.

\begin{conjecture}
For every $n$, P2 can force P1 to complete $\fl{(n-1)/4}$ boxes.
\end{conjecture}

More is true in the computed range. For $n\le9$, at each of the $53{,}172$ positions in Phase~I with P2 to move that
arise when P1 follows the strategy above against every P2 (taking the leftmost edge wherever the strategy leaves a
choice), the least number of boxes P1 can still guarantee (against
an optimal P2, with P1 now playing freely) is exactly
\[
\Bigl\lceil \tfrac12\sum_s \bigl\lceil (a_s+p_s)/2\bigr\rceil \Bigr\rceil ,
\]
where $p_s$ counts the pending boxes of segment $s$. A proof of the conjecture along these lines must handle the
positions P1 can reach by leaving the strategy, for instance by drawing boundary edges herself.

\section*{Verification and AI use}

The folder \texttt{verify/} contains the exact solver (\texttt{solve.cpp}, $n\le10$, with the misère margins; a
packed version for $n=11,12$), a brute force over all edge sets (\texttt{brute.py}, $n\le6$), and
\texttt{strategy.cpp}, which plays the strategy against every P2 for $n\le10$ (with the leftmost edge wherever it leaves a choice), checks Lemma~\ref{lem:inv} and
Lemma~\ref{lem:pot} after every P2 turn, and confirms that the worst case equals $\fl{(n-1)/4}$. A further program,
\texttt{formula.cpp}, checks the formula of Section~5 at every one of the $53{,}172$ positions. Independent programs
written by Codex without reading these (\texttt{verify/independent/}) recompute the optimum for $n\le8$ and test the
strategy, with every permitted free choice, for $n\le9$. Planted errors in the strategy, the potential and the game
rules are all rejected.

Theorem~1 and the Corollary are formalised in Lean~4 with Mathlib (folder \texttt{lean/}), for every $n$ and
with only the standard axioms. The formal statement includes the game itself: the board, the rule that a player who
completes a box moves again, and what it means for P1 to guarantee an outcome against every P2. The strategy of
Section~3 is built inside the proof. The formal proof counts $\sum_s\lceil a_s/2\rceil$ on the undrawn interior
edges (the edges of even rank in their run, which turns (R1) into ``draw the side of even rank'') and does the
counting of Phase~II by pairing undrawn edges with incomplete boxes. Eighteen planted errors in the statements,
the potential and the game rule are all rejected. Section~5 is not formalised.

The values, the tie-breaking rule and the potential were found by Claude (Anthropic) by computer search and then
proved by hand; Codex (OpenAI) checked the proof independently, which led to five local repairs, wrote the
independent programs and searched for prior work. Claude wrote the Lean formalisation. The author takes responsibility for the content.

\end{document}